\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,txfonts}
\usepackage[margin=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,fancyhdr,xcolor,needspace}
\definecolor{ink}{HTML}{193B54}
\definecolor{link}{HTML}{125C78}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Pointwise and multiple polynomial recurrence in nilsystems},
  pdfauthor={Sohail Farhangi (submitting contributor)},
  pdfsubject={100\% AI generated, 100\% Human Reviewed},
  pdfkeywords={nil-Bohr recurrence, nilsystems, generalized polynomials, homogeneous measures}]{hyperref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\GP}{\mathrm{GP}}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\one}{\mathbf 1}
\newcommand{\q}{\boldsymbol q}
\newcommand{\g}{\boldsymbol g}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_{\T}}
\newcommand{\near}[1]{\left\langle #1\right\rangle}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:#1}}}
\DeclareMathOperator{\supp}{supp}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Pointwise and multiple polynomial recurrence\\[2pt] in nilsystems\par}
\vspace{9pt}
Sohail Farhangi \textit{(submitting contributor)}\par
\vspace{4pt}
{\small\color{ink}100\% AI generated\enspace$\cdot$\enspace 100\% Human Reviewed\par}
\end{center}

\begin{abstract}
We prove that a set of positive integers is pointwise recurrent for all nilsystems if and only if it is a set of multiple polynomial measurable recurrence for all nilsystems.
Both properties are equivalent to simultaneous polynomial recurrence of every point.
The equivalences extend to admissible generalized polynomials and to inverse limits of nilsystems.
For times of degree at most $d$ on an $s$-step Haar nilsystem, the multiple correlation of a positive-measure set is bounded away from zero on a nil-Bohr neighborhood of step at most $sd$.
This step bound is sharp.
Divisibility tests on finite cycles characterize admissibility.
We also show that on each fixed Haar nilsystem, topological and measurable recurrence agree for every finite family of integer-valued functions.
\end{abstract}

\section{Introduction}

Suppose that a set $R$ of positive integers supplies a return of every point of every nilsystem to each of its neighborhoods.
Must $R$ contain an $n$ for which
\[
             \mu\bigl(A\cap T^{-n}A\cap T^{-n^2}A\bigr)>0
\]
whenever $A$ has positive measure in a nilsystem?
One can first try to bring a density point $x$ of $A$ back near itself at both times.
The difficulty is that a niltranslation taking $x$ close to itself can move nearby points very differently.
Even a translation fixing $x$ can shear a small ball about $x$.

We give an affirmative answer for any finite collection of polynomial times.
The key observation is that one can choose a neighborhood $V$ of $x$ so that \emph{every} configuration of the given length inside $V$ forces a positive lower bound for the corresponding intersection in $A$.
The initial point of the configuration may vary in $V$.

A \emph{nilsystem} is a compact nilmanifold $X=G/\Gamma$ with a translation $Tx=ax$, where $G$ is a nilpotent Lie group, $\Gamma$ is a discrete cocompact subgroup and $a\in G$.
We allow disconnected groups and spaces.
An $s$-step system has nilpotency class at most $s$ in this presentation.
We write $m_X$ for normalized Haar measure and $\N=\{1,2,\ldots\}$.
For background see Host and Kra~\cite[Chapters~10--11]{HKbook}.

\begin{theorem}\label{thm:main}
For $R\subseteq\N$ the following are equivalent.
\begin{enumerate}
\item For every nilsystem $(X,T)$, every $x\in X$ and every open neighborhood $U$ of $x$, there is an $n\in R$ with $T^n x\in U$.
\item For the same data and any finite list of integer-valued polynomials $q_1,\ldots,q_h$ vanishing at zero, there is an $n\in R$ with $T^{q_i(n)}x\in U$ for all $i$.
\item For every nilsystem $(X,T)$, every measurable $A$ with $m_X(A)>0$ and every such list, there is an $n\in R$ with
\begin{equation}\label{eq:correlation}
       m_X\left(A\cap\bigcap_{i=1}^h T^{-q_i(n)}A\right)>0 .
\end{equation}
\end{enumerate}
Each of \textup{(ii)} and \textup{(iii)} remains equivalent to \textup{(i)} when the polynomials are replaced by integer-valued admissible generalized polynomials.
All these tests can be required to hold for arbitrarily large $n\in R$.
\end{theorem}

The integer-valued polynomials in the theorem include, for example, $\binom{n}{2}$.
Admissible generalized polynomials include $n\lfloor\alpha n\rfloor$, $\lfloor\beta n\lfloor\alpha n\rfloor+1/2\rfloor$, $\lfloor\sqrt{3}\,n^2+1/3\rfloor$, and $n-2\lfloor n/2+1/4\rfloor$ for arbitrary real $\alpha,\beta$.
The precise convention is given in Section~\ref{sec:gp}.
Requiring only that an unrestricted generalized polynomial vanish at zero would make the theorem false.

\subsection{The step bound}

For an open neighborhood $U$ of $x$ put
\[
        N_T(x,U)=\{m\in\Z:T^m x\in U\}.
\]
Write $\F_s$ for the family of subsets of $\Z$ containing such a set from an $s$-step nilsystem.
These are the $\mathrm{Nil}_s$-$\mathrm{Bohr}_0$ sets of Host and Kra~\cite{HK} and Huang, Shao and Ye~\cite{HSY}.
Finite products show that $\F_s$ is closed under finite intersections, and $\F_s\subseteq\F_{s+1}$.
We work on $\Z$ so that time changes can take negative values.
A set $R\subseteq\N$ is \emph{nil-Bohr recurrent of order $s$} if it meets every member of $\F_s$.
Condition~\textup{(i)} of Theorem~\ref{thm:main} is nil-Bohr recurrence of all orders.

\begin{theorem}\label{thm:bound}
Let $s,d\ge1$, let $X=G/\Gamma$ be $s$-step and let $T_1,\ldots,T_h$ be translations by elements of $G$.
Let $q_1,\ldots,q_h$ be integer-valued admissible generalized polynomials of degree at most $d$.
\begin{enumerate}
\item For every $x\in X$ and every open neighborhood $U$ of $x$,
\[
              \{n\in\Z:T_i^{q_i(n)}x\in U\text{ for all }i\}\in\F_{sd}.
\]
\item For every measurable $A\subseteq X$ of positive Haar measure there are $B\in\F_{sd}$ and $c>0$ such that
\begin{equation}\label{eq:bound}
       m_X\left(A\cap\bigcap_{i=1}^h T_i^{-q_i(n)}A\right)\ge c
       \qquad(n\in B).
\end{equation}
\end{enumerate}
The translations need not commute.
If $sd\ge2$, neither assertion holds in general with $\F_{sd-1}$ in place of $\F_{sd}$, even for a single translation and ordinary polynomial times.
\end{theorem}

For a fixed order $D$, one can therefore test all pairs $(s,d)$ with $sd\le D$.
In Section~\ref{sec:equiv} we show that these tests are equivalent to pointwise recurrence of order $D$.
We also give separate equivalences when both $s$ and $d$ are fixed.

\subsection{Related work and proof strategy}

Bergelson and Leibman~\cite{BL} proved polynomial multiple recurrence for commuting transformations, and Leibman~\cite{LN} extended it to nilpotent groups.
For recurrence along admissible generalized polynomials see McCutcheon~\cite[Theorem~B]{Mc}, Bergelson and McCutcheon~\cite[Theorem~1.25]{BM} and Zorin-Kranich~\cite[Theorem~1.1]{ZK}.
Here we ask which prescribed sets $R$ supply the parameter $n$ for every nilsystem.

Huang, Shao and Ye~\cite[Theorems~A(1) and~B]{HSY} describe $\F_s$ by generalized polynomials and show that each member contains the return times of an arithmetic progression of length $s+1$ in some open set of a minimal $s$-step nilsystem.
Host, Kra and Maass~\cite[Corollary~5.3]{HKM} deduce the equivalence of pointwise and $s$-fold topological recurrence on this class.

For integer-valued polynomials vanishing at zero, Tu~\cite[Proposition~5.2 and Theorem~5.3]{Tu} proved that the simultaneous return times of a nonempty open set $U$ in a nilsystem form a nil-Bohr set.
His proof fixes an arbitrary $x\in U$ and, together with his Corollary~3.9, gives Theorem~\ref{thm:bound}\textup{(i)} for a single translation.
For different translations the same $sd$ bound follows from Leibman's linearization theorem~\cite[Proposition~3.14]{Leibman}, \cite[Proposition~2.3]{LC} applied on $X^h$.
Indeed, choose a continuous $f:X^h\to[0,1]$ supported in $U^h$ and equal to one at $(x,\ldots,x)$.
Then $n\mapsto f(T_1^{q_1(n)}x,\ldots,T_h^{q_h(n)}x)$ is a basic $sd$-step nilsequence.
Since its value at zero is one, the set where it exceeds $1/2$ belongs to $\F_{sd}$.
For the formulation using filtrations, see Green, Tao and Ziegler~\cite[Proposition~C.2]{GTZ} and Konieczny~\cite[Lemma~2.14]{K}.
Section~\ref{sec:gp} gives a proof that also covers admissible generalized polynomials.

In a Kronecker system, Griesmer~\cite[Theorem~2.3]{Gr} obtains a correlation exceeding $m_X(A)-\varepsilon$ on a $d$-step nil-Bohr set for polynomial times of degree at most $d$ vanishing at zero.
For each fixed family of integral polynomials vanishing at zero, Hern\'andez~\cite[Theorem~4.8]{H} characterizes both topological and measurable recurrence over the class of Weyl systems of a given step by an associated recurrence test on Kronecker systems.
Corollary~\ref{cor:fixed} compares the two tests on each individual Haar nilsystem for arbitrary integer-valued times.

For $n,2n,\ldots,hn$ in an ergodic system, Huang, Shao and Ye~\cite[Theorem~2.2.4]{HSY} use Bergelson, Host and Kra~\cite[Theorem~1.9]{BHK} to obtain a positive lower bound on a member of $\F_h$ after removing a set of zero upper Banach density.
Tu~\cite[Proposition~4.7]{Tu} obtains positivity for polynomial times vanishing at zero with the same type of exception.
An exceptional set of zero upper Banach density could contain every available parameter in $R$.
On nilsystems we obtain a uniform positive lower bound throughout a member of $\F_{sd}$ by using compactness of homogeneous measures with a common point in their supports~\cite{MS}.
For related decompositions of correlation sequences see Leibman~\cite[Theorem~3.1]{LC}, \cite[Theorem~5.2]{Lnull} and Shalom~\cite[Theorems~1.9 and~1.11]{Sh}.

\paragraph{Provenance.}
Sohail Farhangi is the submitting contributor and proposed the scope of this article.
OpenAI's Codex generated the text and proofs from material supplied by the contributor.
The full article was checked for correctness by Sohail Farhangi.

\section{From open sets to measurable sets}\label{sec:local}

For $E\subseteq X$ and $\g=(g_1,\ldots,g_h)\in G^h$ write
\[
             E(\g)=E\cap g_1^{-1}E\cap\cdots\cap g_h^{-1}E .
\]
The point witnessing $V(\g)\ne\varnothing$ may depend on $\g$.
The lower bound below is uniform over all such tuples.

\begin{proposition}\label{prop:local}
Let $A$ be a measurable subset of a compact nilmanifold $X=G/\Gamma$, and let $x$ be a density point of $A$.
For each $h\ge1$ there are an open neighborhood $V$ of $x$ and a number $c>0$ such that
\[
        V(\g)\ne\varnothing\quad\Longrightarrow\quad m_X(A(\g))\ge c
        \qquad\text{for every }\g\in G^h .
\]
\end{proposition}

\begin{proof}
Let $C$ be the connected component of $x$.
It is open, and any translation carrying a point of $C$ into $C$ preserves $C$.
Thus we may take $V\subseteq C$ and work with $A\cap C$ and the normalized restriction $m_C$ of $m_X$ to $C$.
At the end we multiply the lower bound by $m_X(C)$.
Write $A$ for $A\cap C$ in the proof.
The assertion is immediate if $C$ is a singleton.

Put $H=G^\circ$, the identity component of $G$.
If $x=b\Gamma$, the orbit map $v\mapsto vx$ identifies $C$ with $H/(H\cap b\Gamma b^{-1})$.
Indeed the $H$-orbits are open and connected.
Set $M=C^{h+1}$, $z=(x,\ldots,x)$ and denote the coordinate projections by $\pi_i$, $0\le i\le h$.

\paragraph{Graph measures.}
Suppose $g_iC=C$ for every $i$ and let $\lambda_{\g}$ be the image of $m_C$ under
\[
                u\longmapsto (u,g_1u,\ldots,g_hu).
\]
The graph meets $V^{h+1}$ precisely when $V(\g)\ne\varnothing$.
Our goal is to use this intersection to bound $\lambda_{\g}(A^{h+1})=m_C(A(\g))$ uniformly from below.
All marginals are $m_C$, since each $g_i$ preserves $m_C$.
Its support is a closed orbit of the connected subgroup
\[
      L_{\g}=\{(v,g_1vg_1^{-1},\ldots,g_hvg_h^{-1}):v\in H\}\subseteq H^{h+1}.
\]
This subgroup preserves the graph measure and acts transitively on the graph, hence ergodically.
The use of conjugation here allows the $g_i$ to lie outside $H$.

For a probability $\lambda$ on $M$, let $U_\lambda$ be the group generated by the one-parameter subgroups of $H^{h+1}$ that preserve $\lambda$ and are unipotent in the adjoint representation.
Write $Q(M)$ for the probabilities $\lambda$ for which $U_\lambda$ acts ergodically on $(M,\lambda)$.
All one-parameter subgroups of $H^{h+1}$ are Ad-unipotent by nilpotence.
Thus $U_{\lambda_{\g}}$ contains $L_{\g}$, since a connected Lie group is generated by its one-parameter subgroups.
As $L_{\g}$ already acts ergodically, $\lambda_{\g}\in Q(M)$.

\paragraph{Keeping the diagonal point in the support.}
Suppose the conclusion fails and let $(V_j)$ be a decreasing neighborhood basis at $x$ in $C$.
For each $j$ we can choose $\g_j$ with $V_j(\g_j)\ne\varnothing$ and $\lambda_{\g_j}(A^{h+1})<1/j$.
Choosing $u_j\in V_j(\g_j)$ gives a point on the graph with
\[
              z_j=(u_j,g_{1,j}u_j,\ldots,g_{h,j}u_j)\in V_j^{h+1},
              \qquad z_j\longrightarrow z .
\]
Pass to a weakly convergent subsequence $\lambda_{\g_j}\to\lambda$ on the compact space $M$.
Each marginal of $\lambda$ is $m_C$.

The mass near $z_j$ could tend to zero, so weak convergence alone does not put $z$ in the limiting support.
To apply the theorem of Mozes and Shah we first move each $z_j$ to $z$.
A local section of the orbit map at $z$ gives $v_j\in H^{h+1}$ with $v_j\to e$ and $v_jz_j=z$.
The pushforwards $(v_j)_*\lambda_{\g_j}$ still converge to $\lambda$, since left translation by $v_j$ tends uniformly to the identity on $M$.
These translated measures belong to $Q(M)$ by conjugacy, and all have $z$ in their supports.

By Mozes and Shah~\cite[Corollary 1.2]{MS}, the subset of $Q(M)$ consisting of measures with $z$ in their supports is weakly closed in the space of probabilities.
Consequently $\lambda\in Q(M)$ and $z\in Z:=\supp\lambda$.
For a related equidistribution criterion for connected subnilmanifolds through a fixed point, see the discussion following \cite[Proposition~1.1]{LC}.

\paragraph{The measure on the limiting orbit.}
Let $L=\{\ell\in H^{h+1}:\ell_*\lambda=\lambda\}$ be the invariance group of $\lambda$.
This is a closed Lie subgroup of $H^{h+1}$.
Ratner's measure classification~\cite{Ratner}, in the form recalled in \cite[\S1]{MS}, says that $\lambda$ is algebraic, meaning that its support is a single closed orbit of $L$.
Thus $Z=Lz$ and the same group that acts transitively on $Z$ preserves $\lambda$.

The closed orbit $Z$ is an embedded smooth submanifold, identified with $L/\Delta$, where $\Delta$ is the stabilizer of $z$ in $L$.
Since the stabilizer of $x$ in $H$ is discrete, so is $\Delta$, and the orbit map $p:L\to Z$, $p(\ell)=\ell z$, is a local diffeomorphism.
To see what this implies for $\lambda$, lift it to $L$ by counting points in each fiber.
For Borel $E\subseteq L$ put
\[
   \widetilde\lambda(E)=\int_Z \#\bigl(E\cap p^{-1}(w)\bigr)\,d\lambda(w).
\]
If $E$ lies in an open set on which $p$ is injective, the integrand is simply $\one_{p(E)}(w)$.
For such $E$ we have $\widetilde\lambda(E)=\lambda(p(E))$, which proves local finiteness.
Left translation by $\ell\in L$ carries the fiber over $w$ bijectively onto the fiber over $\ell w$.
Since $\ell$ preserves $\lambda$, we obtain $\widetilde\lambda(\ell E)=\widetilde\lambda(E)$ for all Borel $E\subseteq L$.
Hence $\widetilde\lambda$ is a Haar measure on $L$.
Up to scale, it is given by the smooth volume density obtained by left translating a positive density at the identity.
The local identity $\lambda(p(E))=\widetilde\lambda(E)$ therefore gives a smooth positive density for $\lambda$ on $Z$.

\paragraph{The coordinate projections.}
To use the density of $A$ at $x$, we first show that each restriction $P_i=\pi_i|_Z:Z\to C$ is a submersion.
Write $a=\dim C$ and $D=\dim Z$.
By the rank of $P_i$ at $w\in Z$ we mean the rank of its differential
$d(P_i)_w:T_wZ\to T_{P_i(w)}C$, equivalently the rank of its $a\times D$ Jacobian matrix in local coordinates.
For $\ell=(\ell_0,\ldots,\ell_h)\in L$ we have $P_i(\ell w)=\ell_iP_i(w)$.
Let $\tau_\ell$ and $\tau_{\ell_i}$ denote left translation on $Z$ and $C$, respectively.
The chain rule gives
\[
    d(P_i)_{\ell w}\circ d(\tau_\ell)_w
       = d(\tau_{\ell_i})_{P_i(w)}\circ d(P_i)_w .
\]
Both translations are diffeomorphisms, so their differentials are invertible.
Hence $P_i$ has the same rank at $w$ and $\ell w$, and transitivity makes this rank constant on $Z$.

\needspace{6\baselineskip}
Since $Z$ is compact, $P_i(Z)$ is closed.
It has full $m_C$-measure because $(P_i)_*\lambda=m_C$.
Thus $P_i(Z)=C$, since full support of $m_C$ rules out a nonempty open complement.
If the constant rank were less than $a$, every point of $Z$ would be critical for $P_i$.
By surjectivity every point of $C$ would then be a critical value, contradicting Sard's theorem that the critical values have measure zero.
Thus $d(P_i)_w$ is surjective for every $w\in Z$, so $P_i$ is a submersion and $D\ge a$.
This is where the marginal information compensates for knowing only one point of the diagonal in $Z$.
Compare the argument for a manifold containing the whole diagonal in Bergelson, Leibman and Lesigne~\cite[Lemma 2.3]{BLL}.

\paragraph{Density on the limiting orbit.}
Use balls in fixed smooth local coordinates at $z$ and $x$.
On sufficiently small neighborhoods the densities of $\lambda$ and $m_C$ in these coordinates are bounded above and bounded away from zero.
In particular $\lambda(B_Z(z,r))\asymp r^D$ for small $r>0$, by comparison with the volume of a Euclidean $D$-ball.
Since $P_i(z)=x$, the submersion theorem gives coordinates at $z$ and $x$ in which $P_i$ is projection onto the first $a$ variables.
The change of coordinates is locally bi-Lipschitz, so $B_Z(z,r)$ lies in a product of balls of radii $O(r)$ in $\R^a$ and $\R^{D-a}$.
Integrating over the last $D-a$ variables gives
\[
 \lambda\bigl(B_Z(z,r)\cap P_i^{-1}(C\setminus A)\bigr)
     \ll r^{D-a}m_C\bigl(B_C(x,K_ir)\setminus A\bigr)=o(r^{D})
\]
for some constant $K_i$, since $x$ is a density point.
Summing over the $h+1$ coordinates bounds the mass of $B_Z(z,r)\setminus A^{h+1}$ by $o(r^D)$.
The ball itself has mass comparable to $r^D$, so $\lambda(A^{h+1})>0$.

\paragraph{Passing to the measurable rectangle.}
For every probability $\nu$ on $M$ with all marginals $m_C$ and every continuous $f:C\to[0,1]$, telescoping the product gives
\[
 \left|\nu(A^{h+1})-\int_M\prod_{i=0}^h (f\circ\pi_i)\,d\nu\right|
       \le (h+1)\|\one_A-f\|_{L^1(m_C)} .
\]
Because the marginals agree, a single continuous $L^1(m_C)$ approximation to $\one_A$ makes the error arbitrarily small for every $\lambda_{\g_j}$ and for $\lambda$.
Weak convergence for the continuous product then gives
\[
      m_C(A(\g_j))=\lambda_{\g_j}(A^{h+1})\longrightarrow
      \lambda(A^{h+1})>0 ,
\]
a contradiction.
\end{proof}

\needspace{7\baselineskip}
\begin{corollary}\label{cor:fixed}
Fix a Haar nilsystem $(X,m_X,T)$, functions $q_1,\ldots,q_h:\N\to\Z$ and $R\subseteq\N$.
The following are equivalent.
\begin{enumerate}
\item For every nonempty open $U\subseteq X$, some $n\in R$ satisfies
$U\cap\bigcap_{i=1}^h T^{-q_i(n)}U\ne\varnothing$.
\item For every measurable $A\subseteq X$ of positive measure, some $n\in R$ satisfies \eqref{eq:correlation}.
\end{enumerate}
The equivalence also holds with infinitely many $n$ in both tests.
\end{corollary}

\begin{proof}
For \textup{(i)}$\Rightarrow$\textup{(ii)}, take a density point of $A$ and apply \textup{(i)} to the neighborhood in Proposition~\ref{prop:local}.
Every $n$ witnessing this open return works for $A$, with the same positive lower bound.
The reverse implication follows from full support.
\end{proof}

The distinction between a prescribed point and a moving point matters in this corollary.
For example, the single open-set test on all minimal nilsystems is already equivalent to Bohr recurrence by \cite[Theorem 4.1]{HKM}.
To recover pointwise recurrence at higher step we will use several times simultaneously.

\section{Generalized polynomial changes of time}\label{sec:gp}

Bergelson and Leibman~\cite[Theorem~A(ii)]{BLGP} represent bounded generalized polynomials as piecewise polynomial functions along nilrotations.
Since these functions may be discontinuous, a return near the initial point need not give a return near the initial value.

We use two classes of expressions.
The first describes nil-Bohr neighborhoods.
The second describes the integer times at which we ask for recurrence.
In both cases, degree refers to an upper bound supplied by an expression.
The variable $n$ has degree one, constants have degree zero, sums take the maximum of the degrees, products add them, and rounding does not increase the degree.
A bound $d$ means that there exists a construction of the indicated type with degree at most $d$.

\subsection{Centered expressions}

Write $\T=\R/\Z$ and $\norm{t}=\min_{m\in\Z}|t-m|$.
Let $\near{t}=-\fl{-t+1/2}$ denote a nearest integer, with ties settled in favor of the smaller integer.
Let $\GP_d$ consist of the real-valued expressions on $\Z$ of degree at most $d$ built from $n$ by addition, multiplication, real scalar multiplication and $t\mapsto\near{t}$.
No independent constant term is allowed.
We put $\GP_0=\{0\}$.

This agrees with Huang, Shao and Ye~\cite[Definition 4.1.1]{HSY}.
Indeed, distributing products over sums outside the rounding signs gives sums of terms
\[
                 a n^r\near{P_1(n)}\cdots\near{P_k(n)},
      \qquad r+\sum_{j=1}^k d_j\le d,\qquad P_j\in\GP_{d_j}.
\]
A lone rounded factor is covered by closure under rounding.
Conversely, all their generating expressions are allowed by these rules.
By their Theorem~B,
\begin{equation}\label{eq:hsy}
 B\in\F_s\quad\Longleftrightarrow\quad
 B\supseteq\bigcap_{j=1}^{\ell}\{m\in\Z:\norm{P_j(m)}<\varepsilon\}
 \quad\text{for some }P_j\in\GP_s,\ \varepsilon>0.
\end{equation}
One may use a common tolerance by taking a minimum.
If the definition on the dynamical side is restricted to minimal systems, one takes the orbit closure of the given point, which is a minimal nilsystem of at most the same step~\cite[Theorems~2.19 and~2.21, Corollary~2.20]{Leibman}.

\begin{lemma}\label{lem:compose}
If $P\in\GP_s$ and $Q\in\GP_d$ is integer-valued, then $P\circ Q\in\GP_{sd}$.
In particular, $Q^{-1}B\in\F_{sd}$ for every $B\in\F_s$.
\end{lemma}
\begin{proof}
Substitute the expression for $Q$ for every occurrence of the variable in $P$.
The degree rules multiply the bound by at most $d$, including at each rounding sign.
Apply this substitution to every test in \eqref{eq:hsy}.
\end{proof}

\subsection{Admissible integer times}

We use the one-variable definition of Bergelson, H{\aa}land Knutson and McCutcheon~\cite[\S2]{BHM}, also given in \cite[Definition 4.24]{ZK}.
Let $\G$ be the ring of integer-valued generalized polynomials generated by $\Z[n]$ and the operation
\[
        (p_1,\ldots,p_k)\longmapsto
                  \fl{\sum_{j=1}^k a_j p_j},\qquad a_j\in\R .
\]
Let $\A$ be the smallest ideal of $\G$ containing $n$ and closed under
\begin{equation}\label{eq:admissible}
       (p_1,\ldots,p_k)\longmapsto
          \fl{\theta+\sum_{j=1}^k a_j p_j},
       \qquad 0<\theta<1,\quad a_j\in\R,\quad p_j\in\A .
\end{equation}
Write $\A_d$ for the functions obtainable by these admissible rules with degree at most $d$.
In the ideal operation $pu$, with $p\in\A$ and $u\in\G$, we count the degrees of both factors.
This convention avoids any assumption about whether a shortest unrestricted expression is admissible.

Every ordinary integer-valued polynomial $p$ vanishing at zero belongs to $\A$ with its usual degree, by writing $p=\lfloor p+1/2\rfloor$ and expanding in powers of $n$.
Also every $P\in\GP_d$ is a real linear combination of members of $\A_d$.
This follows by induction, using distributivity for products and the formula for $\near{t}$ for rounding.
Thus $\near{P}$, and in particular $P$ itself when integer-valued, belongs to $\A_d$.
The extra freedom in $\A$ is important because one may multiply by an arbitrary generalized polynomial, with no restriction on its discontinuities.

Bergelson, Hindman and Strauss~\cite[Theorem~4.6]{BHS} decompose a generalized polynomial on $\R$ into finitely many pieces, each given by a centered expression plus a constant.
Lemma~\ref{lem:choices}\textup{(i)} keeps track of the degree and integrality in this argument, with our convention for ties.
Part~\textup{(ii)} removes the constants on a single member of $\F_d$ for admissible times.
For related constant corrections along IP systems see \cite[Theorem~2.8]{BHM}, \cite[\S1.24]{BM} and \cite[Theorem~4.28]{ZK}.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:choices}
Let $d\ge1$.
\begin{enumerate}
\item For every $q\in\G$ given by an expression of degree at most $d$, there is a finite list of functions
\[
              c_j+Q_j,\qquad c_j\in\Z,\quad Q_j\in\GP_d
              \text{ integer-valued},
\]
such that $q(n)\in\{c_j+Q_j(n):1\le j\le\ell\}$ for every $n\in\Z$.
\item If $q\in\A_d$, there exist $E\in\F_d$ and finitely many integer-valued $Q_j\in\GP_d$ such that
\[
                    q(n)\in\{Q_1(n),\ldots,Q_\ell(n)\}\qquad(n\in E).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, split an ordinary polynomial into its constant term and the remaining terms.
Finite lists of this kind are preserved by addition and multiplication, using
\[
        (c+P)(c'+P')=cc'+cP'+c'P+PP'.
\]
In a floor operation, each choice of the inputs gives an argument $b+P$ with $b\in\R$ and $P$ centered.
Then
\[
          \fl{b+P}=\near{P}+\fl{b+P-\near{P}} .
\]
The last summand has only finitely many possible integer values because $|P-\near{P}|\le1/2$.
This proves \textup{(i)} with the stated degree bound, including the case of constant inputs.

For \textup{(ii)} start with the expression $n$.
When adding or subtracting, intersect the two previously obtained neighborhoods and take all sums or differences of the candidates.
When multiplying an admissible function by an arbitrary $u\in\G$, use \textup{(i)} for $u$.
Every product $Q(c+P)=cQ+QP$ is centered and has the required degree.
For \eqref{eq:admissible}, after intersecting the neighborhoods for the inputs, there are only finitely many possible centered expressions $P$ for the sum $\sum a_jp_j$.
Impose also, for every candidate, the condition
\[
                 \norm{P(n)}<\min(\theta,1-\theta).
\]
By \eqref{eq:hsy} the resulting set is in $\F_d$.
There $\lfloor\theta+P(n)\rfloor=\near{P(n)}$ for every candidate.
This establishes the induction.
\end{proof}

\begin{proposition}\label{prop:pull}
For $q\in\A_d$ and $B\in\F_s$ one has $q^{-1}B\in\F_{sd}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:choices}\textup{(ii)},
\[
                 q^{-1}B\supseteq E\cap\bigcap_{j=1}^{\ell} Q_j^{-1}B\quad\text{for some }E\in\F_d,\ Q_j\in\GP_d\text{ integer-valued}.
\]
Apply Lemma~\ref{lem:compose} and $\F_d\subseteq\F_{sd}$.
We need no information about which candidate gives $q(n)$.
\end{proof}

\begin{proof}[Proof of the positive assertions in Theorem~\ref{thm:bound}]
For each $i$, Proposition~\ref{prop:pull} gives $q_i^{-1}N_{T_i}(x,U)\in\F_{sd}$.
Intersecting these sets proves \textup{(i)}.
For \textup{(ii)}, take a density point $x$ of $A$ and choose $V,c$ from Proposition~\ref{prop:local}.
Apply the pointwise assertion with $U=V$.
For every $n$ in the resulting set, $x$ itself witnesses the open intersection in Proposition~\ref{prop:local}.
This gives \eqref{eq:bound}.
Sharpness is proved in Section~\ref{sec:sharp}.
\end{proof}

\needspace{14\baselineskip}
\subsection{A characterization of admissibility}

Bergelson and Leibman~\cite[Theorem~1.12 and Remark~1.13]{BLIP} prove point recurrence along finite polynomial IP systems and discuss an extension to generalized polynomial exponents.
The choice of admissible exponents matters here.
For irrational $\alpha$, the function $q(n)=\lfloor\alpha n\rfloor+\lfloor-\alpha n\rfloor$ vanishes at zero and equals $-1$ everywhere else.
It prevents every nonzero return of a singleton in the two-cycle.
Thus $q\in\G$ and $q(0)=0$ do not imply that $q$ is centered or admissible.
In fact, finite cycles detect admissibility with no increase in degree.

\begin{proposition}\label{prop:cycle}
Let $q\in\G$ have an expression of degree at most $d$, where $d\ge1$.
The following are equivalent.
\begin{enumerate}
\item $q\in\A_d$.
\item For every $s\ge1$ and $B\in\F_s$, one has $q^{-1}B\in\F_{sd}$.
\item For every $m\ge2$, one has $q^{-1}(m\Z)\in\F_d$.
\end{enumerate}
In \textup{(iii)} it suffices to test any one $m\ge2$ larger than all $|c_j|$ in a list from Lemma~\ref{lem:choices}\textup{(i)}.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:pull} gives \textup{(i)}$\Rightarrow$\textup{(ii)}, and the $m$-cycle gives $m\Z\in\F_1$, proving \textup{(ii)}$\Rightarrow$\textup{(iii)}.
If just the indicated single test holds, intersect $q^{-1}(m\Z)$ with all the sets
$\{n:\norm{Q_j(n)/m}<1/(2m)\}$ from Lemma~\ref{lem:choices}\textup{(i)}.
This intersection belongs to $\F_d$ by \eqref{eq:hsy}.
Every $Q_j(n)$ there is divisible by $m$.
Thus any choice $q(n)=c_j+Q_j(n)$ there forces $c_j=0$.
Intersecting further with all $Q_j^{-1}B$ proves \textup{(ii)} by Lemma~\ref{lem:compose}.

\emph{A bounded remainder.}
To prove \textup{(iii)}$\Rightarrow$\textup{(i)}, first observe that the product of two bounded members of $\A_d$ is in $\A_d$.
Indeed, if $v\in\A_d$ and $|v|\le M$ for a positive integer $M$, choose $L>2M$.
For $1\le j\le M$ we have
\[
              \one_{\{\pm v\ge j\}}=\fl{1-j/L\pm v/L}\in\A_d .
\]
Thus $v$ is a signed sum of such indicators.
For two indicators $u,w$ in $\A_d$, the formula $uw=\fl{1/4+(u+w)/2}$ proves the assertion by distributivity.

We claim that each subexpression $p$ of degree $e\le d$ in a construction of $q$ can be written
\begin{equation}\label{eq:remainder}
     p=a+b,\qquad a\in\A_e,\qquad b\in\G\text{ bounded of degree at most }e,
\end{equation}
in such a way that $ub\in\A_d$ for every $\{0,1\}$-valued $u\in\A_d$.
Here $\A_0=\{0\}$.
Put constants in $b$ and the variable $n$ in $a$.
Addition and subtraction preserve the claim.
For a product write
\[
             p_1p_2=(a_1p_2+b_1a_2)+b_1b_2 .
\]
The sum in parentheses is admissible by the ideal rule, and $ub_1b_2=(ub_1)(ub_2)$ is covered by the bounded product observation.
For $p=\fl{\sum_i c_i p_i}$ set $X=\sum_i c_i a_i$, $a=\fl{1/2+X}$ and $b=p-a$.
Then $b$ is bounded, and for every $\{0,1\}$-valued $u\in\A_d$ we have
\[
             ub=\fl{1/2+X+\sum_i c_i u b_i-u/2}-a\in\A_d .
\]
To check the identity, fix $n\in\Z$.
If $u(n)=0$, the right-hand side is $a(n)-a(n)=0$.
If $u(n)=1$, it is $\fl{\sum_i c_i p_i(n)}-a(n)=p(n)-a(n)=b(n)$.
Membership in $\A_d$ follows from \eqref{eq:admissible} and the induction hypothesis $ub_i\in\A_d$.
This proves \eqref{eq:remainder}.

\emph{Removing the remainder.}
Write $q=a+b$ as above and choose $m\ge2$ larger than $\sup_n|b(n)|$.
By \textup{(iii)} and Proposition~\ref{prop:pull},
\[
             E=q^{-1}(m\Z)\cap a^{-1}(m\Z)\in\F_d .
\]
On $E$, $b$ is divisible by $m$ and hence zero.
By \eqref{eq:hsy} choose $P_1,\ldots,P_\ell\in\GP_d$ and $0<\delta<\varepsilon<1/2$ such that
$B=\bigcap_j\{n:\norm{P_j(n)}<\varepsilon\}\subseteq E$, with $\ell\ge1$.
Define
\[
 u_j=\fl{P_j+1-\delta}-\fl{P_j+\delta},
 \qquad u=\fl{1-\frac{1}{2\ell}+\frac{1}{\ell}\sum_{j=1}^\ell u_j}.
\]
Each $u_j$ lies in $\A_d$ since $P_j$ is a real linear combination of members of $\A_d$.
It takes values in $\{0,1\}$ and is one wherever $\norm{P_j}\ge\varepsilon$.
Thus $u\in\A_d$ is the indicator that at least one $u_j$ is one, so $u=1$ off $B$.
Since $b=0$ on $B$, we obtain $b=ub\in\A_d$ and finally $q\in\A_d$.
\end{proof}

In particular, $q\in\G$ is admissible if and only if $q^{-1}(m\Z)$ is a nil-Bohr neighborhood of zero of some finite order for every $m\ge2$.
Indeed, choose the single modulus in Proposition~\ref{prop:cycle} and increase $d$ if necessary to cover the order of its preimage.

A related criterion of Bergelson, Hindman and Strauss~\cite[Corollary~4.9 and Lemma~4.12]{BHS} characterizes a class $\mathcal H$ on $\R$ containing their admissible functions.
It requires $\{x:\norm{\alpha q(x)}<\varepsilon\}$ to meet the set of nonempty finite sums of every infinite real sequence, for all $\alpha\in\R$ and $\varepsilon>0$.
Proposition~\ref{prop:cycle} characterizes $\A_d$ itself on $\Z$ using finite cyclic groups and retains the degree bound.

\section{Equivalences at finite and unbounded step}\label{sec:equiv}

For a finite list $\q=(q_1,\ldots,q_h)$, a \emph{pointwise return} means that $T^{q_i(n)}x\in U$ for every $i$, with $x$ prescribed in the open set $U$.
An \emph{open return} means that some point of $U$ has this property.
A \emph{measurable return} means \eqref{eq:correlation}.
In each test the parameter $n$ must belong to $R$.
The assertions below quantify over every choice of the point and neighborhood, nonempty open set, or positive-measure set, respectively.

\begin{theorem}\label{thm:D}
Fix $D\ge1$ and $R\subseteq\N$.
The following conditions are equivalent.
\begin{enumerate}
\item $R$ is nil-Bohr recurrent of order $D$.
\item On every minimal $D$-step nilsystem, $R$ gives open returns at the times $n,2n,\ldots,Dn$.
\item For every $s,d\ge1$ with $sd\le D$, $R$ gives simultaneous pointwise returns for all finite lists from $\A_d$ on all $s$-step nilsystems.
\item With the same quantifiers as in \textup{(iii)}, $R$ gives measurable returns.
\end{enumerate}
In either \textup{(iii)} or \textup{(iv)} one may restrict to ordinary polynomials in $n\Z[n]$ of degree at most $d$.
One may also replace the open returns in \textup{(ii)} by measurable returns.
\end{theorem}

\begin{proof}
Under \textup{(i)}, Theorem~\ref{thm:bound} gives both \textup{(iii)} and \textup{(iv)} since $\F_{sd}\subseteq\F_D$.
Either conclusion implies \textup{(ii)} by taking $s=D$, $d=1$ and the list $q_j(n)=jn$ for $1\le j\le D$.
This uses only integer-coefficient polynomials.

For the converse, Huang, Shao and Ye~\cite[Theorem A(1)]{HSY} give, for every $B\in\F_D$, a minimal $D$-step nilsystem $(Y,S)$ and a nonempty open $W\subseteq Y$ such that
\begin{equation}\label{eq:progression}
      \left\{m\in\Z:W\cap S^{-m}W\cap\cdots\cap S^{-Dm}W\ne\varnothing\right\}
             \subseteq B .
\end{equation}
Condition~\textup{(ii)} therefore gives $R\cap B\ne\varnothing$.
Corollary~\ref{cor:fixed} gives the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:D} for every $D$.
To see that large parameters are available, let $M\ge1$ and $B\in\F_D$.
If $m>M$, then $B\cap m\Z\in\F_D$ by the finite rotation of order $m$.
Every positive member of this intersection exceeds $M$.
Thus deleting any finite subset of $R$ preserves the hypothesis at each order.
\end{proof}

\subsection{Keeping both the step and the degree fixed}

The previous theorem ranges over all pairs with $sd\le D$.
For a single pair $(s,d)$ one can still pass between pointwise and measurable tests without changing either number.

\begin{proposition}\label{prop:fixedpair}
Fix $s\ge1$ and a class $\mathcal P$ of maps $\Z\to\Z$ closed under multiplication by positive integers.
For a set $R\subseteq\N$, the pointwise, open and measurable return properties for every finite list from $\mathcal P$ on every $s$-step nilsystem are equivalent.
This applies both to ordinary integer-valued polynomials of degree at most $d$ vanishing at zero and to $\A_d$.
\end{proposition}

\begin{proof}
Pointwise returns imply open returns, and Corollary~\ref{cor:fixed} identifies the open and measurable tests.
Suppose we have open returns.
The hypothesis gives a simultaneous return of \emph{some} point of $U$, and our goal is to find a single $n\in R$ with $T^{q_i(n)}x\in U$ for every $i$ at a \emph{prescribed} point $x\in U$.
Given $X,T,x,U$ and $q_1,\ldots,q_h$, apply \eqref{eq:progression} with $D=s$ and $B=N_T(x,U)$.
The hypothesis applies to the auxiliary $s$-step nilsystem $(Y,S)$ and to the enlarged list below, since $\mathcal P$ contains each positive integer multiple of each $q_i$.
In the resulting system apply the open test on $W$ simultaneously at the $sh$ times
\[
                   j q_i(n),\qquad 1\le j\le s,\quad 1\le i\le h .
\]
For the common $n\in R$, \eqref{eq:progression} gives $q_i(n)\in N_T(x,U)$ for each $i$.
This is the required pointwise return.
\end{proof}

\section{Inverse limits and invariant measures}\label{sec:limits}

A measured pro-nilsystem here is an inverse limit of Haar nilsystems.
We require that the factor $\sigma$-algebras form a directed family generating the ambient $\sigma$-algebra modulo null sets.
In a topological inverse limit the factor maps are continuous surjections, and we use the inverse limit topology.
A step bound applies to every stage of the presentation.

\begin{proposition}\label{prop:limits}
Theorems~\ref{thm:main} and~\ref{thm:D} remain valid if the pointwise and measurable tests are extended to the respective inverse limits.
In Theorem~\ref{thm:main} the steps of the factors may be unbounded.
For a measured inverse limit $(X,\mu,T)$ of step at most $s$, $\mu(A)>0$ and $q_1,\ldots,q_h\in\A_d$, the lower bound \eqref{eq:bound} with measure $\mu$ and $T_i=T$ holds on a member of $\F_{sd}$.
With unbounded steps it holds on a member of $\bigcup_{k\ge1}\F_k$.
\end{proposition}

\begin{proof}
For a topological inverse limit, every neighborhood of a point contains the pullback of a neighborhood of its image at some finite stage.
Use Theorem~\ref{thm:bound} at that stage.

For the measured assertion we adapt the conditional expectation argument of Bergelson, Leibman and Lesigne~\cite[Lemma~2.1]{BLL} to a directed family of factors.
For a measured inverse limit put $q_0=0$ and $H=h+1$.
By directedness and generation, functions from individual factors are dense in $L^1$.
Since conditional expectation is contractive, we can choose a factor $\pi:X\to(Y,\nu,S)$ with
\[
   f\circ\pi=\mathbb E(\one_A\mid\pi^{-1}\mathcal B_Y),
   \qquad \|\one_A-f\circ\pi\|_1<\mu(A)/(2H).
\]
Then $E=\{y:f(y)>1-1/(2H)\}$ has positive measure, or the error on $A$ alone would be at least $\mu(A)/(2H)$.

For $n\in\Z$ put $C_n=\bigcap_{i=0}^h S^{-q_i(n)}E$.
Since $\pi^{-1}C_n$ is factor measurable, equivariance of conditional expectation gives
\[
  \mu\bigl(\pi^{-1}C_n\cap T^{-q_i(n)}(X\setminus A)\bigr)
     =\int_{C_n}(1-f\circ S^{q_i(n)})\,d\nu
     \le\frac{\nu(C_n)}{2H}.
\]
Subtracting these $H$ possible failures yields, for every $n$,
\begin{equation}\label{eq:lift}
          \mu\left(\bigcap_{i=0}^h T^{-q_i(n)}A\right)\ge\tfrac12\nu(C_n).
\end{equation}
Apply Theorem~\ref{thm:bound} to $E$ in the chosen factor.
The order is bounded by its step times $d$.
The converses follow by taking constant inverse systems.
\end{proof}

For a topological inverse limit equipped with the compatible Haar measures, Corollary~\ref{cor:fixed} also passes to the limit.
Indeed, apply Proposition~\ref{prop:local} to $E$ in the proof above and pull the resulting open set back to $X$.
Every open return to this pullback gives a fixed positive lower bound in \eqref{eq:lift}, even for arbitrary integer functions.
Conversely, the inverse limit measure has full support.

\begin{corollary}\label{cor:invariant}
In the measurable assertions of Theorems~\ref{thm:main} and~\ref{thm:D} for a single nilrotation $T$, one can test every $T$-invariant Borel probability.
\end{corollary}
\begin{proof}
Every ergodic invariant probability is Haar measure on a minimal orbit closure, which is itself a nilsystem of at most the original step~\cite[Theorems~2.19 and~2.21, Corollary~2.20]{Leibman}.
Indeed, take a generic point and use unique ergodicity on its orbit closure.
For a general invariant probability giving $A$ positive mass, a positive measure of ergodic components give $A$ positive mass.
On each of these, some $n\in R$ gives a positive intersection.
As $R$ is countable, a single $n$ works on a positive measure of components, and integration gives the claim.
The converse includes Haar measure as a special case.
\end{proof}

For general minimal systems, Glasscock et al.~\cite[Theorem~A]{GKL} and Kousek~\cite[Theorem~A]{Kou} compare return times of open sets along essentially distinct polynomials with those on pro-nilfactors up to an exceptional set that is not piecewise syndetic.
Such exceptions matter for a prescribed $R$.
Alweiss~\cite[Theorem~1.14]{Alw} constructed a set that is nil-Bohr recurrent of every order and fails double topological recurrence in general minimal systems.
For an exposition see Green~\cite{Green}.

\needspace{11\baselineskip}
\section{Sharpness of the step bound}\label{sec:sharp}

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:bound}]
Put $k=sd\ge2$, choose an irrational $\alpha$ and set
\[
                R_k=\{n\in\N:\{\alpha n^k\}\in[1/4,3/4]\}.
\]
By Frantzikinakis, Lesigne and Wierdl~\cite[Theorem 1.4]{FLW}, $R_k$ is a set of $(k-1)$-fold measurable recurrence.
By Theorem~\ref{thm:D} it meets every member of $\F_{k-1}$, so a return set disjoint from $R_k$ will prove sharpness.
Indeed, if either assertion held with $\F_{k-1}$ in place of $\F_k$, taking $x\in U$ in \textup{(i)} or $A=U$ in \textup{(ii)} would force the open return set of every nonempty open $U$ to contain a member of $\F_{k-1}$ and hence to meet $R_k$.
We will construct an $s$-step nilsystem and a nonempty open $U$ for which no $n\in R_k$ gives a simultaneous return at the times $n^d,2n^d,\ldots,sn^d$.

We use the skew shift from the proof of \cite[Proposition~3.2(i)]{FLW} in dimension $s$ with increment $n^d$ (see also \cite[Example~5.11]{HKM}).
On $\T^s$ put
\[
        T(x_1,\ldots,x_s)=(x_1+\alpha,x_2+x_1,\ldots,x_s+x_{s-1}),
\]
with just the first coordinate when $s=1$.
Writing $M$ for its linear part, this is a translation on
$(\R^s\rtimes_M\Z)/(\Z^s\rtimes_M\Z)$ by $((\alpha,0,\ldots,0),1)$.
Indeed each coset has a representative $(x,0)$, unique modulo $\Z^s$ in the first coordinate.
The commutator subgroup lies in $(M-I)\R^s$, and every further commutator with the ambient group introduces another factor of $M-I$.
Since $(M-I)^s=0$, this is an $s$-step nilsystem.

For $m\ge0$ the binomial formula gives
\[
      (T^m x)_s=\sum_{r=0}^{s-1}\binom mr x_{s-r}+\binom ms\alpha\pmod 1 .
\]
The $s$th finite difference with increment $n^d$ annihilates the terms involving $x$ and multiplies the leading coefficient $\alpha/s!$ by $s!(n^d)^s$.
Consequently
\[
      \sum_{j=0}^s(-1)^{s-j}\binom sj (T^{jn^d}x)_s=\alpha n^{sd}\pmod 1 .
\]
Let $U=\{x:\norm{x_s}<2^{-s-2}\}$.
If $x, T^{n^d}x,\ldots,T^{sn^d}x$ all lie in $U$, the triangle inequality gives
$\norm{\alpha n^{sd}}<2^s 2^{-s-2}=1/4$.
This is impossible for $n\in R_k$.
Hence even the open return set for $q_j(n)=jn^d$, $1\le j\le s$, misses $R_k$.
This open return set cannot belong to $\F_{k-1}$.
The pointwise return set for any chosen $x\in U$ and the positive-correlation set for $A=U$ are subsets of this open return set, proving both assertions.
\end{proof}

\end{document}